\documentclass[11pt]{article}
\usepackage[margin=0.94in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\DeclareMathOperator{\tr}{tr}
\newcommand{\D}{\mathcal D}
\newcommand{\CM}{\mathrm{CM}}
\title{Discarded versus retained intermediate records in a quantum-memory test: exact activation and sharp joint precision costs}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\href{https://orcid.org/0009-0004-1291-515X}{ORCID 0009-0004-1291-515X}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We compare collective untagged control, a retained noisy laboratory qubit, and a retained weak-measurement label for the same qubit collision process, with the operational classical-memory class as the common null. The target transfers half an excitation into a depolarized memory and ends in a full exchange. Its full process requires quantum memory when the memory retention $\eta$ exceeds $1/3$, yet no number of independent copies with a single joint untagged intervention distinguishes it from a physical classical-memory process for $\eta\le1/2$. Throughout the hidden interval $h=\eta-1/3\in(0,1/6]$, one retained qubit with independently calibrated depolarizing retention $\mu>0$ suffices, requiring $\Theta((\mu h)^{-2})$ independent calls at fixed error. The same order holds for a single stored binary L\"uders label of strength $\tau$ and calibrated reporting contrast $\beta$, with $\mu$ replaced by $|\beta|\tau$ when reporting bias stays away from deterministic extremes. A fixed hidden-coin mixture of two genuine classical-memory processes matches the entire untagged marginal and yields matching information bounds against adaptive single-call protocols. The retained-qubit experiment can also calibrate its unknown positive retention using the same physical interface. These are resource-specific results, not general nonactivation or hardware claims.
\end{abstract}

\section{Question and common comparison class}
The availability of a sequence of controlled gates is not equivalent to access to their intermediate records. Restricted process tomography and witnesses of temporal correlations established this point in general \cite{milz,white}. In particular Milz, Pollock and Modi exhibit a final-exchange example with correlations that disappear under unitary-only controls, and a two-copy, system-only exchange that prepares a decorrelated input (Eqs.~16, 26--27 in \cite{milz}). Giarmatzi and Costa use temporal entanglement as a necessary obstruction to classical memory \cite{giarmatzi}; the operational class of classical-memory realizations is distinguished from weaker or larger classes in \cite{taranto}. An ancillary probe has also been used in collision-model experiments with a map-based memory criterion \cite{backer}. Here we fix a single physical circuit and the larger, common instrument-based null, rather than propose a new general witness. The question is when an accessible record overcomes blindness and what the actual trial cost is when both the record and the excess memory retention become weak. We give a common physical comparator; simple inversion or a nonzero span alone would not yield the lower bound.

The input qubit is $A$, incoming middle system $B$, outgoing middle system $D$, inaccessible memory $E$, and final observable system $C$. The initially pure memory and first real exchange give the isometry
\[
 L|0\rangle=|00\rangle,\qquad L|1\rangle=(|10\rangle+|01\rangle)/\sqrt2
\]
in order $B,E$. This is implemented by a unitary fixing $|00\rangle,|11\rangle$, mapping $|10\rangle$ as above and $|01\rangle$ to $(|01\rangle-|10\rangle)/\sqrt2$. The memory undergoes
\[
 \D_\eta(X)=\eta X+(1-\eta)\tr(X)I/2,\quad 0\le\eta\le1.
\]
The last joint unitary is full SWAP of $D,E$, so $E$ emerges as $C$ and $D$ is traced out. Denote the full one-intervention process by $T_\eta$, with pre-intervention joint state $\omega_\eta(\rho)=(\mathrm{id}_B\otimes\D_\eta)(L\rho L^\dagger)$.

The classical-memory null is one physical instrument $\{\mathcal A_j:A\to B\}$ with CP elements summing to a trace-preserving map, and CPTP conditional channels $\mathcal B_j:D\to C$. Every actual intervention $\mathcal M$ is responded to by
\[
 \Gamma_{\mathcal M}(\rho)=\sum_j\mathcal B_j[\mathcal M(\mathcal A_j(\rho))].
\]
An outcome is included through its subnormalized branch map. This includes general classical shared randomness and conditional future dynamics; it does not allow the process to access an external preparation or control-setting label, and the same instrument and channels must be used for all settings. Attached laboratory degrees of freedom are tensor-extended identities for the device maps, except for their specified laboratory control/noise. Arbitrary correlated joint instruments are allowed in the $n$-copy null. No sufficiency of PPT is assumed for this class.

\section{The two boundaries and the all-copy reduction}
For any locally applied trace-preserving middle control with no retained output except $C$, tracing out its full output gives
\[
 \rho_C=\Lambda_\eta(\rho),\quad \Lambda_\eta=\D_\eta\circ\mathcal L,\qquad
 \mathcal L\begin{pmatrix}a&b\\c&d\end{pmatrix}=
 \begin{pmatrix}a+d/2&b/\sqrt2\\c/\sqrt2&d/2\end{pmatrix}.
\]
The normalized Choi matrix of this channel is
\[
 J_\eta=\begin{pmatrix}
 (1+\eta)/4&0&0&\eta/(2\sqrt2)\\
 0&(1-\eta)/4&0&0\\
 0&0&1/4&0\\
 \eta/(2\sqrt2)&0&0&1/4
 \end{pmatrix}.
\]
The central partial-transpose block has determinant $(1+\eta)(1-2\eta)/16$, negative for $\eta>1/2$. For $\eta=1/2$ an explicit measure-and-prepare realization is as follows. For $z\in\{1,i,-1,-i\}$ put $r_z=(|0\rangle+z|1\rangle)/\sqrt2$, $c_z=\sqrt{2/3}|0\rangle+\bar z\sqrt{1/3}|1\rangle$. Use four POVM effects $M_z=(3/8)|r_z^*\rangle\langle r_z^*|$ preparing $|c_z\rangle\langle c_z|$, together with effects $I_b=|b\rangle\langle b|/4$ preparing $|b\rangle\langle b|$, $b=0,1$. They sum to identity, and the Choi product sum $\frac12\sum_jM_j^T\otimes\sigma_j=J_{1/2}$ follows by cancellation of the phase terms. For smaller $\eta$ multiply these effects by $2\eta$ and add effect $(1-2\eta)I$ preparing $I/2$. Thus $\Lambda_\eta$ is entanglement-breaking (EB) for $\eta\le1/2$ by its explicit measure-and-prepare form, and is not EB above $1/2$. A genuine classical-memory simulator $M_\eta$ uses the maps $\mathcal A_j(\rho)=\tr(M_j\rho)I/2$ (with the scaled effects as appropriate), $\mathcal B_j(Y)=\tr(Y)\sigma_j$. It passes a real middle qubit and discards its later output.

The full process is CM for $\eta\le1/3$: $\D_{1/3}$ is an equal mixture of the three Pauli dephasing channels, each measure-and-prepare; smaller retentions mix this with complete replacement. Implement that channel by storing only the outcome, preparing the future memory conditioned on it, and retaining the actual system wire. For $\eta>1/3$, prepare $|1\rangle$ so the memory and incoming system start in $|\Psi^+\rangle=(|01\rangle+|10\rangle)/\sqrt2$, with $\D_\eta$ on its memory half. If full controls are available, measuring $B$, recording the outcome and replacing $D$ with a fixed state allows joint tomography of this two-mode state with the final $C$. For every classical instrument and fixed replacement state, the reconstructed pre-measurement/output pair is separable (the explicit product mixture is in Section 4). The target state is Bell-depolarized and entangled for $\eta>1/3$, e.g. $\langle XX+YY-ZZ\rangle=3\eta>1$. Thus this full-intervention description is not CM. Equivalently, the normalized full Choi state is $[(\mathrm{id}_{A\prime B}\otimes\D_\eta)|\Omega\rangle\langle\Omega|]\otimes I_{D'}/2$ up to permutation, with $|\Omega\rangle=(|000\rangle+|110\rangle/\sqrt2+|101\rangle/\sqrt2)/\sqrt2$ in order $A',B,C$ (the first mathematical index is $A'$). Across $(A'B)|C$, the Schmidt weights before noise are $3/4,1/4$; the partial-transpose principal minor in the exchanged Schmidt directions has determinant $3(1+\eta)(1-3\eta)/64$, negative above $1/3$. Every CM instrument has a positive product expansion across $(A'B)|(D'C)$, hence a positive partial transpose. The Choi argument uses no experimental reference.

\begin{theorem}[All-copy blindness]
For every finite $n\ge1$ independent identical copies, arbitrary joint trusted input, one arbitrary joint untagged middle unitary, and arbitrary joint terminal POVM, a common operational $\CM_n$ simulator exists exactly for $\eta\le1/2$. The full independent physical process is CM exactly for $\eta\le1/3$. The sufficient observational construction also works for any joint trace-preserving middle operation with no additional retained record.
\end{theorem}
\begin{proof}
For the actual circuit the product of final SWAPs exposes the whole joint memory register. The joint observed state is $\tr_{B^n}\omega_\eta^{(n)}(\rho)=\Lambda_\eta^{\otimes n}(\rho)$ independently of any TP control on the entirely discarded joint register. This is equality of joint states, not a conclusion from one-site marginals. For $\eta\le1/2$, let $Q_{\mathbf j}=\bigotimes_i M_{j_i}$ and $\Sigma_{\mathbf j}=\bigotimes_i\sigma_{j_i}$. The instrument $\rho\mapsto\tr(Q_{\mathbf j}\rho)I/2^n$ and conditional replacement $Y\mapsto\tr(Y)\Sigma_{\mathbf j}$ are legal for all joint inputs and all controls, even though the null permits arbitrary joint classical memory. They realize exactly the joint target output; the probabilities of product effects on entangled inputs need not factorize.
Conversely, for every common CM instrument the observed average over independent uniformly chosen Pauli middle operations on the $n$ wires is the channel $\rho\mapsto\sum_j\tr(\mathcal A_j^*(I)\rho)\mathcal B_j(I/2^n)$, EB by construction. If it matched the target then, fixing all other inputs and tracing all other outputs, it would realize the non-EB $\Lambda_\eta$ for $\eta>1/2$, contradiction. Full CM membership tensors below $1/3$. Otherwise the actual tensor-product full Choi operator is not PPT across the joint early/late cut: partial trace of all but one copy would preserve PPT, yet yields the single-copy NPT Choi operator just calculated. A joint CM realization necessarily has a positive product expansion across that joint cut, contradiction. This avoids assuming that unobserved continuing-system wires could not carry quantum information in a reduced test. No assertion is made for asynchronous nonidentical processes or arbitrary terminal coupling.
\end{proof}
The all-copy result is a model-specific direct reduction, not a general theorem that products of projected-equivalent processes remain equivalent under joint interventions. In particular an extra system can be used as a temporary reset by swapping with a known pure state, but if all such system wires are then discarded, no record of the removed state survives.

\section{One common comparator on the hidden interval}
Take $\eta=1/3+h$ for $0<h\le1/6$. The two resources below are compared in different experiments, always one physical process call per trial. The key refinement for matching costs is the CM process
\[
 Q_h=(1-6h)T_{1/3}+6hM_{1/2}. \tag{1}
\]
Both components are actual physical CM processes, selected by a fixed hidden coin before each independent call. This single simulator applies to all input and control choices and to both new resource contracts. For any untagged TP experiment its final-system marginal matches $\Lambda_\eta$ exactly by affinity. For a joint laboratory qubit that is ultimately traced out, this equality holds for every initial possibly entangled laboratory/input state, since tracing the laboratory qubit leaves the same reduced input and the marginal of $C$ is unaffected by joint local TP control. The replacement component is independent of the middle quantum output, even with a retained laboratory system.

For any fixed setting (including partial outcomes or a terminal joint measurement), the target probabilities are affine in $\eta$: $p_\eta=\eta p_1+(1-\eta)p_0$ for the same physical end point circuits. The simpler comparator $T_{1/3}$ consequently obeys
\[
 |p_\eta-p_{1/3}|=h|p_1-p_0|\le3h p_{1/3}. \tag{2}
\]
This follows outcome by outcome even on zero-probability events and will handle the large-record-strength regimes. Also, for any fixed untagged auxiliary setting, the target's and $Q_h$'s terminal joint states before laboratory noise, $P,Q$, have $\|P-Q\|_1\le14h$, by the affine difference from $T_{1/3}$ (at most $2h$) and that from the physical mixture (at most $12h$). Together with equality of the reduced $C$ state this is the needed quantitative matching of the observable marginal.

\section{Retaining one laboratory qubit}
The new resource is a single laboratory qubit $R$, initially fresh and preparable jointly with $A$. Allow one joint unitary on $B,R$ and one final arbitrary POVM on $R,C$. Between the joint control and final POVM the laboratory qubit has a specified independent depolarizing channel $\D_\mu$, common to target and null. No intermediate label, other retained quantum system, or coherent cross-trial memory is allowed. The ordinary system--environment interaction is unchanged.

\begin{theorem}[Sharp auxiliary cost]
At $\mu=0$ the hidden target has a common classical-memory simulator for all permitted settings. For $\mu>0$ and $0<h\le1/6$, the number of independent calls needed for fixed worst-case binary error below $1/2$ against all operational CM processes is $\Theta((\mu h)^{-2})$, uniformly over $\mu\in(0,1]$. Classical history-dependent settings with a hard count cap cannot improve this order. If $\mu$ is unknown but fixed in $[\mu_{\min},1]$ with known positive floor, the optimum worst-case order is $\Theta((\mu_{\min}h)^{-2})$ with calibration calls counted.
\end{theorem}
\begin{proof}
For the upper, take input $|1\rangle$ and $R=|0\rangle$. The middle joint SWAP transfers the old $B$ to $R$ and sends the fixed $|0\rangle$ down $D$. Under any CM process the terminal state before laboratory noise is
\[
 \sum_j \mathcal A_j(|1\rangle\langle1|)\otimes\mathcal B_j(|0\rangle\langle0|),
\]
a normalized separable state (first factors subnormalized). Under the actual process the state before laboratory noise is $ (\mathrm{id}\otimes\D_\eta)|\Psi^+\rangle\langle\Psi^+|$. Select uniformly one of $XX,YY,-ZZ$, measure the product (a $\pm1$ score $S$). For product Bloch vectors $r,c$, $r_xc_x+r_yc_y-r_zc_z\le1$ by Cauchy--Schwarz, hence the score on every separable state after the common laboratory channel has mean at most $\mu/3$. On the target its mean is $\mu\eta$, giving gap $\mu h$. Independent trials and Hoeffding at a midpoint give the claimed upper. Notably the final target pair can be separable (when $\mu\eta\le1/3$); the comparator is the same calibrated image of the CM null, not the set of all separable final pairs.

For unknown fixed $\mu$, a calibration setting sends fresh $R=|0\rangle$ through the same laboratory channel and uses identity middle control. The marginal of $R$ is independent of the process, so the measured $Z_R$ has mean $\mu$ exactly. Mix the science and calibration settings with probabilities $1/2$, recording $2S$ or $-2Z_R/3$, respectively. The expectation is at least $\mu_{\min}h$ on the target and nonpositive on every admissible null, regardless of its actual allowed $\mu$. The absolute score is at most two; this accounts for all trials of calibration. No claim for arbitrary uncalibrated laboratory channels is made.

For the lower at $\mu\le1/2$, use (1) and the pre-noise terminal states from Section 3. Since $\tr_R(P-Q)=0$,
\[
 (\D_\mu\otimes\mathrm{id})(P-Q)=\mu(P-Q),\qquad
 (\D_\mu\otimes\mathrm{id})(Q)\succeq(1-\mu)I_R/2\otimes\Lambda_\eta(\rho_A)\succeq I_4/16.
\]
The latter uses $\eta\le1/2$ and the fully mixed replacement part of $\D_\eta$. For any terminal positive effect $F$, the absolute probability difference is at most $14\mu h\tr F$ (operator norm is at most trace norm), while the comparator probability is at least $\tr F/16$. Therefore the likelihood ratio deviation is at most $224\mu h$, and KL divergence is at most the chi-square bound $(224\mu h)^2$ for each allowed setting. This is uniform even if the input uses entanglement with $R$ and the control is arbitrary. At $\mu=0$ exact equivalence holds. At $\mu\ge1/2$, (2) bounds the KL per setting by $9h^2\le36\mu^2h^2$ against another common CM process. The chain rule and binary-decision data processing in Section 6 give the hard-budget lower. For unknown retention use $\mu=\mu_{\min}$ under both hypotheses for the bound.
\end{proof}

\section{Retaining one noisy weak label}
For comparison retain no laboratory qubit; instead use one real binary L\"uders measurement with effects $E_{a|n}=(I+a\tau n\cdot\sigma)/2$, $a=\pm1$, arbitrary unit direction $n$, $0\le\tau\le1$. The actual branch has Kraus $\sqrt{E_{a|n}}$ with arbitrary before/after unitary controls. There is no reset, postselection or side channel communicating tester settings to the process. To make the precision contract explicit, let the recorded sign $r$ be drawn conditionally on the true outcome $a$ with
\[
 \mathbb E[r|a]=\alpha+\beta a,\qquad |\alpha|+|\beta|\le1.
\]
The observer sees only $r$. Reporting noise acts independently conditional on $a$ and is common to the device comparisons. We assume a fixed $\kappa>0$ with $|\alpha|\le1-\kappa$ and calibrated sign of $\beta$; its contrast magnitude is used to set the statistical resolution. Bias itself need not be known. Ideal tags are $\alpha=0,\beta=1$.

\begin{theorem}[Sharp tagged cost]
In the identical hidden interval the target and a common CM process have identical allowed records at $\beta\tau=0$. Otherwise the optimal fixed-error independent-call count is $\Theta((|\beta|\tau h)^{-2})$, uniformly in $h,\tau,\beta$ at the fixed bias margin $\kappa$. The lower bound covers arbitrary history-dependent classical choices and terminal POVMs depending on the reported outcome.
\end{theorem}
\begin{proof}
Use input $|1\rangle$. Choose axis $j=x,y,z$ uniformly, and independently reverse it by a fair sign $d$. The physical L\"uders measurement is along $d\sigma_j$. Then apply a uniformly random Pauli (one actual unitary per trial, not a reset) independently of both labels and of the pre-control. For the target the partial trace after the last SWAP gives subnormalized $C$ state $\tr_B[(E_{a|j,d}\otimes I)\omega_\eta]$. For every CM process the actual post-Pauli average gives
\[
 \sum_l\tr(E_{a|j,d}\mathcal A_l(\rho))\mathcal B_l(I/2).
\]
This is the corresponding measurement of the separable normalized state $\sum_l\mathcal A_l(\rho)\otimes\mathcal B_l(I/2)$; the state is independent of chosen axes and labels. Measure terminal $\sigma_j$, outcome $b=\pm1$. Let $s=(1,1,-1)$. Score $\mathrm{sgn}(\beta)s_jdrb$. Averaging $a,r$ and the independent reversal $d$ inserts exactly $\beta\tau\sigma_j$ on the earlier leg: the term $d\alpha I$ cancels. Thus the mean is at most $|\beta|\tau/3$ on all CM processes and equals $|\beta|\tau\eta$ on the target. This is a $\pm1$ score without division by a small contrast, discarded trials, or postselection. It gives a matching upper via Hoeffding.

For the converse put $X_\eta=\tr_B[((n\cdot\sigma)\otimes I)\omega_\eta(\rho)]$ so $-\Lambda_\eta(\rho)\preceq X_\eta\preceq\Lambda_\eta(\rho)$ and $\|X_\eta\|_1\le1$ (write it as the difference of the two positive projective branches). For every physical pre/post control, final SWAP produces the true subnormalized state $(\Lambda_\eta(\rho)+a\tau X_\eta)/2$. The replacement simulator $M_{1/2}$ gives a fair label and $\Lambda_{1/2}$ independently of the post-control. Hence the difference between the target and (1) in each true branch is $a\tau Y/2$, with
\[
 Y=X_\eta-(1-6h)X_{1/3},\qquad
 \|Y\|_1\le h\|X_1-X_0\|_1+6h\|X_{1/3}\|_1\le8h .
\]
After reporting, by linearity the difference in the subnormalized state for $r$ is precisely $r\beta\tau Y/2$. This remains valid with post-control and terminal measurement depending on the report: at each fixed report the target and both comparator components have terminal marginals unaffected by that control. Define $z=|\beta|\tau$. If $z\le\kappa/2$, the comparator report state from $T_{1/3}$ is at least $((1-|\alpha|-z)/2)\Lambda_{1/3}\succeq(\kappa/4)\Lambda_{1/3}$. The $M_{1/2}$ component has an equally strong lower bound, giving the mixed comparator report state $\succeq(\kappa/4)\Lambda_\eta\succeq \kappa I/16$. For any positive terminal effect at that report, the absolute probability difference is at most $4zh\tr F$ and the comparator probability is at least $\kappa\tr F/16$. Thus every outcome likelihood-ratio deviation is bounded by $64zh/\kappa$, giving KL at most $(64zh/\kappa)^2$. For $z=0$ exact equality with (1) follows. For $z\ge\kappa/2$, the same physical endpoint probability argument (2) bounds KL against $T_{1/3}$ by $9h^2\le36z^2h^2/\kappa^2$. Each comparator is common across allowed settings; zero denominators outside the first region are handled by (2).
\end{proof}

\section{Statistical meaning and limitations}
For fixed $0<\epsilon<1/2$ (e.g. $\epsilon=0.05$), use a hard cap $N$ on independent process calls, with intermediate laboratory resources exactly as specified and no cross-call coherent storage. The KL chain rule bounds the entire adaptive classical transcript by $N$ times the uniform per-call bound. A binary test accepting the target with probability at least $1-\epsilon$ and each CM null with probability at most $\epsilon$ requires KL at least $(1-2\epsilon)\log((1-\epsilon)/\epsilon)>0$ by data processing. This proves the uniform lower orders and applies to earlier stopping under a deterministic cap by unused padding. The signed bounded scores above and a midpoint threshold have error at most $\exp[-Ng^2/8]$ for gap $g=\mu h$ or $g=z h$ (a conservative constant); the unknown-retention paired score has bounded range four and threshold $\mu_{\min}h/2$. Consequently the proof counts actual trials, not postselected events or operator-space ranks. It does not give optimal constants, expected stopping costs, or coherent multi-call testing.

The three resource comparisons have a common physical circuit and null. Their distinction can be summarized as follows:
\begin{center}
\begin{tabular}{p{0.40\linewidth}p{0.22\linewidth}p{0.23\linewidth}}
\toprule
Available intermediate record & Hidden interval & Fixed-error calls\\
\midrule
None, arbitrary parallel joint TP control & Invisible & No finite count\\
One retained laboratory qubit & $\mu>0$ & $\Theta((\mu h)^{-2})$\\
One retained noisy L\"uders report & $|\beta|\tau>0$ & $\Theta((|\beta|\tau h)^{-2})$\\
\bottomrule
\end{tabular}
\end{center}
 Repeated untagged parallel control cannot substitute for either retained record at any finite number of copies in a single joint slot. A single weak record succeeds at arbitrarily small positive calibrated strength, but the quantitative cost diverges jointly as the resource and the excess $h$ vanish. An auxiliary qubit may be useful even after its entanglement-breaking laboratory noise, precisely because its calibrated image of the null is a strictly smaller subset of the observed separable states. The auxiliary can be self-calibrated in this specified depolarizing family; we do not infer self-calibration of a general unknown tag channel or laboratory noise. The weak label and laboratory qubit have identical asymptotic call orders when their effective strengths agree; equality of optimized constants or hardware cost is not asserted.

Earlier work already supplies the limited-control SWAP obstruction, the entanglement-breaking and process-separability tests, and the possibility of using ancillas or selective operations. The all-$n$ extension by itself is a direct reduction. The matched two-parameter statistical orders here use the explicit common simulator (1) and direct normalized scores, not a mere count of recovered linear directions or a test against a factorized null. This model-specific comparison is not a general activation theorem for other terminal angles or unrestricted memory classes. The comparison with experiment-oriented ancilla studies \cite{backer} is at the level of resource choice; no transfer of apparatus noise, experimental numbers or applicability to their dynamics is claimed. An unknown direction-dependent noise map, untrusted readout, non-independent calls, and postselection require separate analysis.

\section*{AI disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}